\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor,graphicx}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Erd\H{o}s Problem 257 in all sufficiently large bases},
 pdfsubject={Irrationality of arbitrary infinite Lambert subsums and a bound on repetitions}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Cset}{\mathcal C}
\newcommand{\thm}[1]{\hyperref[#1]{Theorem~\ref*{#1}}}
\newcommand{\lem}[1]{\hyperref[#1]{Lemma~\ref*{#1}}}
\newcommand{\sect}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\propref}[1]{\hyperref[#1]{Proposition~\ref*{#1}}}
\begin{document}
\begin{center}
{\fontsize{17}{21}\selectfont\bfseries Erd\H{o}s Problem 257 in all sufficiently large bases\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
In 1968 Erd\H{o}s suggested that for some integer \(b\ge2\) an
infinite selection from
\[
                 \frac1{b-1},\quad\frac1{b^2-1},\quad
                 \frac1{b^3-1},\quad\ldots
\]
might have a rational sum. We prove that this can happen for at most
finitely many bases. For every sufficiently large integer \(b\),
every infinite selection has irrational sum. This remains true even
if each term can be used up to \(\lfloor\delta b\rfloor\) times,
for an absolute constant \(\delta>0\).

Now allow up to \(b\) copies of each term and suppose an infinite
selection has rational sum. We prove that many of its exponents
must have the same number \(s\) of prime factors, counted with
multiplicity. For one fixed \(s\) bounded by an absolute constant
and for every \(\epsilon>0\), more than \(x^{1-\epsilon}\) distinct
selected exponents in \((x/2,x]\) have exactly \(s\) prime factors
for arbitrarily large \(x\).
The single-copy problem in base two, Erd\H{o}s Problem~257, remains open.
\end{abstract}

\section{Subtracting one from every denominator}

Fix an integer \(b\ge2\). Choose infinitely many terms from
\[
                 \frac1b,\quad\frac1{b^2},\quad
                 \frac1{b^3},\quad\ldots
\]
It is easy to obtain a rational sum. Taking every other term,
starting with the second, gives \(1/(b^2-1)\). Any repeating
pattern of choices works.

Now subtract one from every denominator. Our previous sum,
\(1/(b^2-1)\), is itself the second term of the new list.
Can we still obtain a rational sum by choosing \emph{infinitely}
many terms?

\begin{theorem}\label{main}
There is an absolute constant \(B\) such that for every integer
\(b>B\) and every infinite set \(A\) of positive integers,
\[
                        \sum_{d\in A}\frac1{b^d-1}\notin\Q .
\]
More generally, let \(M\) be a positive integer and allow up to
\(M\) copies of each term. Every infinite selection has irrational
sum whenever \(b>BM\).
\end{theorem}

The cutoff is uniform over all choices of exponents, although
the proof gives no useful numerical value for \(B\). The linear
dependence on \(M\) has the right order. With \(b\) copies we can
make every number between zero and the sum of all the copies,
including \(1/b\), which requires infinitely many terms
(\sect{copies}).

\subsection{The question at small bases}

Erd\H{o}s proved the irrationality of the full sum for every
integer base \(b\ge2\) in 1948 \cite[pp.~63--64]{E48}. In 1968
he wrote that he knew of no base and infinite selection giving a
rational sum, though he thought such a choice likely
\cite[p.~222, (2)]{E68}. He proved irrationality for pairwise
coprime exponents with \(\sum_{d\in A}1/d<\infty\) and stated
that coprimality could be dropped. Cook gives a proof of this
extension \cite[\S1.1]{Cook}.

For base two, Erd\H{o}s and Graham asked whether every infinite
selection has irrational sum \cite[p.~62, (iii)]{EG},
\cite[p.~105]{E88}. This is \href{https://www.erdosproblems.com/257}{Erd\H{o}s
Problem~257}.

Under a hypothesis on prime tuples, the argument recorded by Davis
\cite{Davis} gives infinite selections summing to \(2^{-m}\)
for every sufficiently large \(m\). Hong obtains this conclusion
and a density theorem under a uniform Hardy--Littlewood hypothesis
\cite[Corollary~16 and \S9]{UHL}. Our argument uses no such hypothesis.

Write \(\Omega(d)\) for the number of prime factors of \(d\)
with multiplicity, so \(\Omega(12)=3\) and \(\Omega(1)=0\).
Even when enough copies are available to make rational sums,
we can say something about the exponents that must occur.

\begin{theorem}\label{layer}
There are absolute positive integers \(r,A_*\) and absolute
constants \(C,\beta>0\) with the following property. In any
integer base \(b\ge2\), choose infinitely
many terms with at most \(b\) copies of each. Let \(A\) be the set
of exponents used. If the sum is rational, there are fixed positive
integers \(c\le A_*\) and \(h\) with \(\Omega(c)+h\le r\) such
that for arbitrarily large \(x\), at least
\[
                         x\exp\bigl(-C(\log\log x)^2\bigr)
\]
distinct \(d\in A\cap(x/2,x]\) have the form
\[
                  d=c p_1\cdots p_h,\qquad
             x^\beta<p_1<\cdots<p_h,\qquad p_i\text{ prime}.
\]
\end{theorem}

Thus the multiplier and the number of primes stay the same
along an unbounded sequence of intervals. Put \(s=\Omega(c)+h\).
Each of these exponents has exactly \(s\) prime factors. Their
number exceeds \(x^{1-\epsilon}\) for every fixed \(\epsilon>0\)
once \(x\) is sufficiently large along this sequence.
In particular, for \(A_r(x)=\#\{d\in A:d\le x,\ \Omega(d)\le r\}\),
\[
                 \limsup_{x\to\infty}\frac{\log(1+A_r(x))}{\log x}=1 .
\]

Return to single copies. Split the list according as
\(\Omega(d)\le r\) or \(\Omega(d)>r\), using the same \(r\) for
every base. Every infinite selection from the first list has
irrational sum by Hong \cite[Corollary~2]{Hong}, who allows a
growing bound on the number of \emph{distinct} prime factors.
Every infinite selection from the second list has irrational sum
by \thm{layer}. A counterexample at base two would have to draw
infinitely often from both lists.

The size of the primes in \thm{layer} also matters. For example,
allow all multiples of \(n^2+1\) for all sufficiently large integers
\(n\). We prove that every infinite selection of allowed exponents
gives an irrational sum, even in base two. The argument in
\sect{covers} applies to a general family of divisors.

\subsection{Why compare two parts of the same series?}

On expanding each term as a geometric series, the coefficient of
\(b^{-n}\) is the number of divisors of \(n\) that we chose. A
large coefficient can affect many earlier digits through carries.
Erd\H{o}s used congruences at consecutive positions to control these
carries \cite[pp.~63--64]{E48}, \cite[pp.~222--223]{E68}.

Imagine cutting this expansion after \(y\) places and moving the
tail \(y\) places to the left. The first coefficient of the tail
now has weight \(1/b\). If the sum is rational, the fractional
parts of the rescaled tails eventually repeat. Two cuts a whole
number of periods apart must therefore give tails that differ by
an integer.

Consider first a selection without repetitions. We will arrange
for the first coefficients at two such cuts to differ by at least
one and at most an absolute constant. We will also keep the total
effect of all later differences below \(1/(4b)\). At large \(b\)
this puts the difference of the two rescaled tails strictly between
zero and one.

The difficulty is to make the constants absolute. Even the second
coefficient in each tail can be enormous. We prescribe a common
factor of the two integers at that position. Every selected divisor
of the common factor cancels. The key is to count how many of its
divisors can still contribute when multiplied by new primes.

\section{What rationality forces}\label{setup}

Let \(1\le M\le b\) and let \(f(d)\in\{0,1,\ldots,M\}\) count
the copies taken at exponent \(d\). We assume throughout the proof
that the support \(A=\{d:f(d)>0\}\) is infinite and that
\[
    S=\sum_{d\ge1}\frac{f(d)}{b^d-1}\in\Q .
\]
This covers the full range of \thm{layer}. For \thm{main} it
suffices to prove \(b\le BM\) in this range, since \(B\ge1\)
makes the inequality automatic when \(M>b\).

\subsection{Two integrality conditions}

Let \(\tau(n)\) count the positive divisors of \(n\). Put
\[
 F(n)=\sum_{d\mid n}f(d),\qquad
 T(y)=\sum_{j\ge1} b^{-j}F(y+j)\quad(y=0,1,\ldots).
\]
We call \(j\) the depth after the cut at \(y\). Since
\(F(n)\le M\tau(n)\le Mn\), all the series converge absolutely.
Summing first over the multiples of each \(d\) gives
\begin{equation}\label{tails}
 T(y)=\sum_{d\ge1}\frac{f(d)b^{\,y\bmod d}}{b^d-1}
     =b^y S-\sum_{n=1}^{y} b^{y-n}F(n).
\end{equation}
In particular \(T(0)=S\). Choose \(Q\ge1\) with \(QS\in\Z\).
When \(y>0\), every summand in the first expression is at least
its value at zero, and the inequality is strict for every
\(d\in A\) greater than \(y\). Thus
\begin{equation}\label{gap}
                         T(y)-S\ge 1/Q .
\end{equation}
This comparison is used in Cook \cite[\S1.1]{Cook},
\cite[Lemma~6]{Variation} and Hong \cite[Lemma~4]{Hong}.

We use \eqref{gap} only to get started. The bound \(1/Q\) can be
arbitrarily small. For the rest of the proof observe that
multiplication by \(b\) on the residue classes modulo \(Q\) makes
\(b^y\bmod Q\) eventually periodic. For a period \(D\ge1\),
\begin{equation}\label{period}
     T(y)-T(y')\in\Z\qquad
     (y\equiv y'\pmod D,\quad y,y'\text{ sufficiently large}).
\end{equation}
Even if \(Q\) shares primes with \(b\), the initial segment before
periodicity causes no problem. We can take both cuts as late as we wish.

\subsection{Which divisors can change?}\label{mult}

Write \(P^-(u)\) for the least prime factor of \(u>1\). For
each positive integer \(t\) define
\[
 \Cset_t=\{c\in\N:\text{ for every }z\text{ there exists }u>1
   \text{ with }P^-(u)>z,\ \Omega(u)\le t,\ cu\in A\}.
\]
Here \(\N=\{1,2,\ldots\}\). Both the multiplier \(c\) and the
bound \(t\) stay fixed as the primes of \(u\) tend to infinity.
We will deduce from
\eqref{gap} that some \(\Cset_t\) is nonempty. Write
\[
                       a_0=\min\bigcup_{t\ge1}\Cset_t
\]
once we have proved this. We will initially know no bound for
\(a_0\), or for the least \(t\) with \(a_0\in\Cset_t\).

Here is the advantage of using the \emph{least} such multiplier.
Suppose the integers at a given depth are \(m u\) and \(m u'\).
The factor \(m\) is fixed, and each cofactor has a bounded number
of prime factors, all sufficiently large. In
\begin{equation}\label{variable}
            F(mu)=F(m)+\sum_{c\mid m}\ \sum_{\substack{w\mid u\\w>1}}f(cw),
\end{equation}
we have used \((m,u)=1\). The term \(F(m)\) cancels on subtraction.
For every \(c<a_0\), the inner sum vanishes by the definition of
\(a_0\). The map \(c\mapsto m/c\) gives
\begin{equation}\label{complement}
                  \#\{c\mid m:c\ge a_0\}\le m/a_0 .
\end{equation}
For example, if \(m=12\) and \(a_0=5\), only \(6\) and \(12\)
can contribute to a change. More generally, for any
integer \(m\le 2a_0\), at most two divisors can contribute
in this way, however many divisors \(m\) has. When \(m=a_0\)
there is just one candidate.

We use this observation twice. First we set \(m=a_0\) at a
carefully chosen depth. The change there will force a change
among the first few positions, where the sieve gives an absolute
bound for the number of prime factors of a cofactor. We then
use the exponents found at these early positions to make a
bounded change at any prescribed depth.

\section{Sampling successive integers}\label{sampling}

A congruence fixes some of the prime factors of \(y+j\).
We need to keep the other factors large, especially at one
chosen depth \(J\). It would be too costly to impose the same
lower bound on the primes at every depth. We weaken it as \(j\)
grows, but give \(J\) the same treatment as the first position.

For \(j\ge1\) put
\[
       \rho_j=\frac{1}{2^{22}(j+1)^3},\qquad
       R(j)=\lceil 2/\rho_j\rceil,\qquad R_0=R(1).
\]
We adapt the progression sieve of
\cite[Lemma~5]{Variation}. See also Hong \cite[Lemma~3]{Hong}
and \cite[\S2.1]{Patterns}. We give the proof in
\hyperref[app]{Appendix~\ref*{app}} to specify precisely which
estimates are independent of the progression. All implied
constants are absolute unless indicated otherwise. Unsubscripted
logarithms are natural.

\begin{lemma}\label{sieve}
Fix \(1\le J\le H\), a modulus \(W\) divisible by all primes
through \(4H\), and a residue \(s\bmod W\). Write
\[
           y=s+Wz,\qquad g_j=(s+j,W),\qquad u_j=(y+j)/g_j .
\]
Assume \((u_j,W)=1\) for every \(z\in\Z\) and \(1\le j\le H\).
For all sufficiently large \(X\) there is a sample of at least
\[
       \frac{X}{4W}\exp\bigl(-C(\log\log X)^2\bigr)
\]
such \(y\) in \((X,2X]\), with the following properties.
\begin{enumerate}
\item[(i)] Through depth \(H\), every prime factor of \(u_j\)
exceeds \(X^{\rho_j}\), and \(\Omega(u_j)\le R(j)\). At \(j=J\)
the stronger bounds \(X^{\rho_1}\) and \(R_0\) apply.
\item[(ii)] Under uniform sampling, for every positive integer
\(d\) and every residue \(h\),
\[
           \Prob(z\equiv h\bmod d)\ll 2^{\omega(d)}/d+X^{-2/3},
\]
where \(\omega(d)\) counts distinct prime factors.
\item[(iii)] For \(j\le H\), \(\E\tau(u_j)\ll (j+1)^C\).
If \(g_j\le jU(j)\) for \(j>H\), where
\[
             U(j)=j(j+1)(j+2)^{3+\lceil\sqrt{3j}\rceil},
\]
then \(\E\tau(y+j)\ll 2^{j/4}\) for all \(j>H\).
\end{enumerate}
The constant \(C\) is absolute. How large \(X\) must be may
depend on all the fixed data.
\end{lemma}

The precise form of \(U\) comes from the congruences below.
What matters is that \(\log U(j)=o(j)\). The allowance \(2^{j/4}\)
in (iii) leaves ample room for summation against \(b^{-j}\).

\begin{lemma}\label{start}
Some \(\Cset_t\) is nonempty.
\end{lemma}
\begin{proof}
Take \(J=1,\ W=(4H+2)!\) and \(s=0\) in \lem{sieve}.
For \(j\le H\), \(g_j=j\) and each prime of \(W\) has the
same valuation in \(y+j\) as in \(j\), since its valuation in
\(W\) is strictly larger. For later \(j\), \(g_j\mid j\).
Thus
\[
      \E\sum_{j>H}b^{-j}F(y+j)\ll M\sum_{j>H}2^{-3j/4}.
\]
Fix \(H\) large enough to make this less than \(1/Q\).
For every sufficiently large \(X\) take a sample point with
tail less than \(1/Q\). By \eqref{gap} some \(j\le H\)
satisfies \(F(y+j)>F(j)\). By \eqref{variable} there is a
\(c\mid j\) with \(cw\in A\) for some \(w>1\) dividing \(u_j\).
As \(X\) tends to infinity, some \(c\) occurs along a subsequence.
It belongs to \(\Cset_{R(H)}\).
\end{proof}

\section{Changing one prescribed factor}\label{pairsec}

In \cite[Lemma~5]{Patterns} two cuts are compared by changing
one prescribed prime power. Here we insert an entire product \(v\)
at depth \(J\) on one side. Fix \(a\ge a_0\) and \(1\le J\le H\).
The other positions through \(H\) must keep the same prescribed
factors on both sides, however large the primes of \(v\) are.

\begin{lemma}\label{pair}
Let \(v>1\) have all prime factors greater than \(4H\) and
greater than every prime factor of \(aD\). There are two
progressions modulo the same fixed \(W\) whose residues agree
modulo \(D\). For all sufficiently large \(X\) they have samples
as in \lem{sieve} such that
\begin{align}
 y+J&=av u,           & y'+J&=a u',  \label{center}\\
 y+j&=m_j u_j,        & y'+j&=m_j u'_j
                 &&(1\le j\le H,\ j\ne J). \label{side}
\end{align}
The factors \(av,a,m_j\) shown on the right are the full parts
supported on primes dividing \(W\). The remaining factors satisfy
\lem{sieve}(i), with \(u,u'\) subject to the bound \(R_0\). Moreover
\begin{equation}\label{boundm}
                  m_j\le\gcd(a,|J-j|)\,U(j).
\end{equation}
Write \(\Delta_j=F(y+j)-F(y'+j)\). Choose \(y,y'\) independently
and uniformly in their respective samples. For every integer \(n\ge0\),
\begin{equation}\label{cost}
       \E\sum_{\substack{j>n\\ j\ne J}} b^{-j}|\Delta_j|
                 \le C M\,\frac a{a_0}\,\frac{2^{n/4}}{b^{n+1}}
\end{equation}
with an absolute constant \(C\).
\end{lemma}

Two features of \eqref{boundm} serve different purposes.
Using the bound \(a\) for the gcd gives \eqref{cost}, independent
of how late we place \(J\). Using \(|J-j|\) instead will allow us
to force \(\Delta_j=0\) at every other position in a fixed window
if \(a_0\) is too large.

\subsection{The congruences}

Use exactly the primes through \(4H\) and the primes dividing
\(aDv\) to form \(W\). We write \(p^e\parallel a\) if \(e\) is
the exact exponent of \(p\) in \(a\). At each prime choose
representatives \(s_p,s'_p\) for the two progressions.
\begin{enumerate}
\item For \(p^e\parallel a\) take \(s_p=s'_p\) in \([0,2p^e)\)
with \(p^e\parallel s_p+J\). Of the two choices congruent to
\(-J\bmod p^e\), at most one gives a multiple of \(p^{e+1}\).
\item For \(p^e\parallel v\) take \(s_p=p^e-J\) and \(s'_p=0\).
\item At every other prime choose \(s_p=s'_p\) equal to \(0\)
or \(1\) so that \(p\nmid s_p+J\).
\end{enumerate}
Take the exponent of \(p\) in \(W\) at least its exponent in \(D\)
and strictly larger than the valuations of all the positive integers
\(s_p+j,s'_p+j\) through depth \(H\). The Chinese remainder
theorem gives the two progressions. Only primes of \(v\) distinguish
them, and none divides \(D\). At such a prime only \(s_p+J\)
is divisible by \(p\) among the two lists through \(H\).
This proves the assertions about the fixed parts in
\eqref{center} and \eqref{side}.

For example, take \(a=12,\ v=29,\ H=J=5\) and suppose \(D=6\).
Use \(7\) at \(2\), \(1\) at \(3\) and \(5\), and \(0\) at
the other primes through \(20\). At \(29\) use \(24\) on one
side and \(0\) on the other. The parts supported on \(W\) are
\begin{center}
   \includegraphics[width=.91\linewidth]{diagram.pdf}
\end{center}
At depth one the representative \(7\) gives \(7+1=8\),
twice the factor \(\gcd(12,5-1)=4\) forced by divisibility at
depth five. We must allow for such extra powers in \eqref{boundm}.

\subsection{Extra powers and the tail}

For either progression write \(g_j\) for the gcd at depth \(j\)
with \(W\). Consider any \(j\ne J\), even beyond \(H\).
The primes where the representative is chosen by rule~3
together contribute a divisor of \(j(j+1)\). On the second
progression we may include the primes of \(v\) in this group.

For the remaining primes let \(p^e\) be the power prescribed at
depth \(J\). Up to exponent \(e\) the contribution divides
\(|J-j|\), since \(p^e\mid s_p+J\) on the first progression,
and likewise on the second for the relevant primes. A higher power
requires
\[
             p^{e+1}\le s_p+j<2p^e+j,\qquad (p-2)p^e<j .
\]
For \(p\ge3\) this implies \(p^2<3j\). Each such prime, and
also \(2\), contributes an extra factor at most \(2+j\) beyond
\(p^e\). The same bounds hold with \(s'_p\) in place of \(s_p\).
They remain valid when the valuation is capped at its exponent in \(W\).

Through \(H\), only primes of \(a\) enter this calculation
away from \(J\), giving \eqref{boundm}. Beyond \(H\), the
contribution up to the prescribed exponents still divides
\(|J-j|\) even when primes of \(v\) occur. Thus \(g_j\le jU(j)\)
for \(j>H\), independently of \(v\). This last observation lets
us choose \(H\) before we have found the product to insert.

\subsection{Bounding the difference}

Apply \lem{sieve} separately on the two progressions. The
prescribed valuations make the cofactors through \(H\) coprime
to \(W\). In \eqref{side} every divisor of \(u_j\) or \(u'_j\)
has at most \(R(H)\) prime factors, all exceeding \(X^{\rho_H}\).
As there are only finitely many \(c<a_0\), for all sufficiently
large \(X\) none of them can contribute to \eqref{variable}
with \(w>1\). Equations \eqref{variable} and \eqref{complement}
give
\[
 |\Delta_j|\le M\,\frac{m_j}{a_0}\bigl(\tau(u_j)+\tau(u'_j)\bigr).
\]
In particular \(\Delta_j=0\) if \(m_j<a_0\). For the mean,
\eqref{boundm} and \lem{sieve}(iii) give
\[
         \E|\Delta_j|\ll M\,\frac a{a_0}\,U(j)(j+1)^C
                     \ll M\,\frac a{a_0}\,2^{j/4}
               \qquad(1\le j\le H,\ j\ne J).
\]
For \(j>H\) the last estimate holds by the bound for both full
divisor counts, since \(a/a_0\ge1\). Sum the resulting geometric
series, whose ratio is at most \(2^{-3/4}\), to obtain
\eqref{cost}. This proves \lem{pair}. No independence between
positions was used. \hfill\(\square\)

\section{Forcing a change near the beginning}\label{first}

We have found arbitrarily large exponents \(a_0 u\) in \(A\)
with \(\Omega(u)\) bounded, but that bound may still depend on
the putative rational sum. Our next step makes the bound absolute
at the expense of allowing a multiplier a little larger than \(a_0\).

\begin{lemma}\label{firstchange}
There are absolute positive integers \(K,B_0\) with the following
property. We can fix \(J>K,\ H=J\) and \(v\) in \lem{pair},
with \(a=a_0\), so that for every sufficiently large \(X\),
\begin{equation}\label{prob}
          \Prob\bigl(\Delta_j\ne0\text{ for some }1\le j\le K\bigr)
                      \ge 1/2 .
\end{equation}
At these depths \(m_j\le B_0a_0\). Consequently some
\(c\le B_0a_0\) belongs to \(\Cset_{R(K)}\).
\end{lemma}

We want \(b^{-J}\Delta_J\) to be small enough to stay below
one and large enough to dominate the errors beyond \(K\).
Inserting many selected divisors gives a lower bound at \(J\),
as in Hong \cite[\S4]{Hong}. But the sieve leaves a cofactor
\(u\) in \(a_0vu\), and products of its primes with parts of
\(v\) could create many more selected divisors. To control this
increase we first choose how many prime factors to allow in \(v\).
We then choose \(J\) to fit the resulting count.

\subsection{Allowing room for the cofactor}

We adapt the growth argument of \cite[Lemma~6]{Variation}.
Here the sieve allows at most \(R_0\) prime factors in the
cofactor, however large \(J\) is. We therefore need to control
the increase in a maximum when its argument grows by just
the fixed amount \(R_0\). Put
\[
 P(v)=\sum_{\substack{w\mid v\\w>1}} f(a_0 w),\qquad
 V(t)=\lim_{z\to\infty}\ \max_{\substack{v>1,\ P^-(v)>z\\\Omega(v)\le t}}P(v)
       \quad(t\ge1).
\]
For fixed \(t\) the maximum is a nonincreasing integer as \(z\)
increases, bounded between \(0\) and \(M2^t\). It stabilizes, so
we can attain \(V(t)\) above any sufficiently large prime cutoff.

Also \(V(t)\) tends to infinity. Indeed, let \(a_0\in\Cset_{t_0}\).
For any \(s\) we can find \(s\) pairwise coprime \(w_i>1\)
with \(a_0w_i\in A\), \(\Omega(w_i)\le t_0\), all of whose primes
exceed any prescribed cutoff. At each step raise the cutoff above
all previous primes. Their product gives \(V(st_0)\ge s\), and
\(V\) is nondecreasing.

For arbitrarily large \(t\) we have
\begin{equation}\label{growth}
                      V(t+R_0)\le 2^{2R_0}V(t).
\end{equation}
Otherwise iteration from a sufficiently large \(t\) with \(V(t)>0\)
would eventually violate \(V(t+nR_0)\le M2^{t+nR_0}\).
We can absorb the entire factor \(2^{2R_0}\) by moving the chosen
position a fixed number of places to the right.

\subsection{Choosing the depth}

We will leave \(k\) places to absorb the possible increase and
another \(k\) to keep the error small compared with \(b^{-k}\).
Choose an absolute integer \(k\) so large that, with \(C\)
from \eqref{cost},
\[
             2^{2R_0+1-k}<1/4,\qquad C\,2^{-k/2}<1/8 .
\]
Set \(K=2k\) and \(B_0=\max_{1\le j\le K}U(j)\). Take \(t\)
satisfying \eqref{growth} with \(V(t)>4M2^{R_0} b^K\). Put
\[
                  J=\lfloor\log_b V(t)\rfloor+k,\qquad H=J .
\]
In particular \(J>K\). The unshifted logarithm would put the
contribution of \(V(t)\) between \(1\) and \(b\). The extra
\(k\) places put it between \(b^{-k}\) and \(b^{1-k}\).

Choose \(v\) attaining \(V(t)\) with \(\Omega(v)\le t\).
Require its primes to exceed the thresholds in \lem{pair}, the
stabilization thresholds for \(V(t)\) and \(V(t+R_0)\), and the
cutoff excluding all multipliers \(c<a_0\) with at most \(t+R_0\)
new prime factors. This is possible because the number of imposed
thresholds is finite. Now let \(X\) tend to infinity with \(v\)
and both progressions fixed.

At depth \(J\), divisors of \(a_0\) alone cancel. Every contributing
divisor with a factor from \(vu\) or \(u'\) must have multiplier
exactly \(a_0\), since every proper divisor of \(a_0\) is smaller.
For large \(X\), \eqref{center} therefore gives
\[
       \Delta_J=P(vu)-P(u'),\qquad
       V(t)-M2^{R_0}\le\Delta_J\le V(t+R_0).
\]
The lower bound uses nonnegativity and \(v\mid vu\).
By \eqref{growth} and the choice of \(k\),
\begin{equation}\label{window}
       \tfrac34 b^{-k}\ \le\ b^{-J}\Delta_J
                 <2^{2R_0} b^{1-k}<\tfrac14 .
\end{equation}

For all other depths beyond \(K\), \eqref{cost} gives
\[
 \E\sum_{\substack{j>K\\j\ne J}}b^{-j}|\Delta_j|
       \le C M\,2^{k/2}b^{-2k-1}
       \le C\,2^{-k/2} b^{-k}<\tfrac18 b^{-k},
\]
since \(M\le b\). With probability at least \(1/2\) the sum on
the left before averaging is less than \(b^{-k}/4\). For any such
pair, if all counts through \(K\) agreed, \eqref{window} would give
\(0<T(y)-T(y')<1\), contrary to \eqref{period}. This proves
\eqref{prob}.

For \(j\le K\), \eqref{boundm} gives \(m_j\le B_0a_0\).
A difference at \(j\) requires a divisor \(cw\in A\) with
\(c\mid m_j\) and \(w>1\) dividing \(u_j\) or \(u'_j\).
Here \(\Omega(w)\le R(K)\) and \(P^-(w)>X^{\rho_K}\). Some
\(c\) recurs for arbitrarily large \(X\), as required for
\lem{firstchange}. \hfill\(\square\)

\section{A bounded change at any depth}\label{second}

By \lem{firstchange} we can fix \(c\le B_0a_0\) and find
\(cw\in A\) with \(\Omega(w)\le R(K)\) and \(P^-(w)\) as large
as we please. We can now insert a fixed number of these products
and bound the change at the prescribed depth by an absolute
constant times \(M\).

\subsection{Choosing the repeated terms}

When \(M=1\), it suffices to choose more products than the number
of divisors that can contribute on the other side. With repetitions
there is a potential loss. A single divisor on the other side
could count \(M\) times. Inserting \(M\) times as many products
would make the number of possible divisors exponential in \(M\).
We avoid that loss by using the largest multiplicity available
arbitrarily far out.

\begin{lemma}\label{bounded}
There are an absolute constant \(B_1\) and a multiplier \(a\)
with \(a_0\le a\le B_0a_0\) such that for any fixed \(1\le J\le H\)
we can choose \(v\) in \lem{pair} so that every sampled pair
for sufficiently large \(X\) satisfies
\[
                             1\le\Delta_J\le B_1 M .
\]
\end{lemma}
\begin{proof}
Put \(R=R(K)\) and let \(m\) be the largest positive integer for
which some \(a\le B_0a_0\) has
\[
            f(aw)=m,\qquad w>1,\qquad \Omega(w)\le R
\]
with \(P^-(w)\) arbitrarily large. Such an integer exists by
\lem{firstchange} and finiteness of the possible multiplicities.
Fix a corresponding \(a\). Then \(a\ge a_0\). Above one prime
cutoff, for every \(c\le B_0a_0\) and every \(w>1\) with
\(\Omega(w)\le R\), we have \(f(cw)\le m\). Indeed there are
only finitely many \(c\) and forbidden multiplicities. Any failure above arbitrarily
large cutoffs would contradict the maximality of \(m\).

Take \(s=B_0 2^{R_0}+1\) pairwise coprime such \(w_i\) with
\(f(aw_i)=m\). Use \(v=w_1\cdots w_s\) in \lem{pair}. Choose
the primes large enough also to exclude all multipliers below
\(a_0\) with up to \(sR+R_0\) new prime factors. This fixes \(v\)
before \(X\) tends to infinity.

Subtract the common contribution \(F(a)\) at depth \(J\).
On the side \(y'+J=au'\), at most \(a/a_0\le B_0\) divisors of
\(a\) can contribute with a divisor of \(u'\) greater than one.
As \(\Omega(u')\le R_0\le R\), each term counts at most \(m\)
times. Hence
\[
              F(au')-F(a)\le B_0 2^{R_0}m=(s-1)m .
\]
On the side \(y+J=avu\), the distinct \(aw_i\) alone contribute
\(sm\) in addition to \(F(a)\). This gives \(\Delta_J\ge m\).
For the upper bound, count all eligible divisors on this side,
using \(\Omega(vu)\le sR+R_0\) and the original limit of \(M\)
copies. We get
\[
           \Delta_J\le F(avu)-F(a)\le B_0 2^{sR+R_0} M .
\]
The coefficient of \(M\) is the required \(B_1\).
\end{proof}

\subsection{Bounding the base}

\begin{proof}[Proof of \thm{main}]
Take \(H=J=1\) in \lem{bounded}. The first position changes
\(T(y)-T(y')\) by an amount between \(1/b\) and \(B_1M/b\).
By \eqref{cost} with \(n=1\),
\[
               \E\sum_{j>1} b^{-j}|\Delta_j|
                      \le C B_0\,2^{1/4} M/b^2 .
\]
Choose \(B\ge1\) so large that \(B_1/B<1/4\) and
\(C B_0 2^{1/4}/B<1/4\). If \(b>BM\), some pair has the
displayed tail less than \(1/(4b)\). Hence
\[
              0<\frac{3}{4b}<T(y)-T(y')<\frac14+\frac1{4b}<1 .
\]
This contradicts \eqref{period}.
\end{proof}

\subsection{Bounding the least multiplier}

At small bases the second term need not be small compared with
the first. We can still rule out a large value of \(a_0\). It
would make every other count in a long fixed interval agree,
allowing us to place the change far enough along for its upper
bound to fall below one.

\begin{lemma}\label{small}
There is an absolute constant \(A_0\) such that \(a_0\le A_0\).
\end{lemma}
\begin{proof}
Fix \(J\) so large that \(B_1 2^{1-J}<1/4\).
Next fix \(H>J\) so large that \(C B_0 2^{J-3H/4}<1/4\).
Use \lem{bounded} with these choices. Since \(M\le b\),
\[
                 b^{-J}\le b^{-J}\Delta_J
                      \le B_1 b^{1-J}<1/4.
\]
By \eqref{cost} again,
\[
       b^J\,\E\sum_{j>H} b^{-j}|\Delta_j|
              \le C B_0\,2^{H/4} b^{J-H}<1/4 .
\]
If \(a_0>A_0:=\max_{1\le j\le H,\ j\ne J}|J-j|U(j)\), then
\eqref{boundm} gives \(m_j<a_0\) throughout this range. So
\(\Delta_j=0\) there for all sufficiently large \(X\). Choosing
a pair with tail less than \(b^{-J}/4\) once more contradicts
\eqref{period}.
\end{proof}

\section{How many exponents must have few prime factors?}\label{many}

The first comparison succeeds on at least half the pairs at
every sufficiently large scale. We now use this frequency.
The extraction of disjoint sets of primes follows
Hong \cite[Lemma~4]{Hong} and \cite[Lemma~5]{Patterns}. The
bounds for the small multiplier and the number of prime factors
in those arguments could depend on the rational sum. Here we
can fix both in advance.

\begin{proposition}\label{mass}
There are an absolute positive integer \(A_*\) and absolute
constants \(\eta,\kappa,C_*>0\) with the following property. Suppose that \(S\) in
\sect{setup} is rational, \(A\) is infinite and \(1\le M\le b\).
For sufficiently large \(X\) put
\[
 \mathcal B_X=\{d\in A:d\le3X,\ d=cw,\ c\le A_*,\
                    w>1\text{ squarefree},\ P^-(w)>X^\eta\}.
\]
Then
\begin{equation}\label{recip}
            \sum_{d\in\mathcal B_X}\frac1d
                  \ge\exp\bigl(-C_*(\log\log X)^2\bigr).
\end{equation}
At least \(\kappa X^\eta\) members may be chosen with the same
\(c\) and pairwise coprime \(w\)'s. This \(c\) may depend on \(X\),
and the threshold for \(X\) may depend on the sum.
\end{proposition}

\begin{proof}
Return to the progressions fixed in \lem{firstchange}. Set
\(A_*=B_0 A_0\) and \(\eta=\rho_K\).
By \lem{small}, \(m_j\le A_*\) for all \(j\le K\).
With probability at least \(1/2\), some \(cw\in A\) occurs
as in the last paragraph of \sect{first}, with \(w>1\)
dividing one of the two cofactors at such a depth.

For \(p\nmid W\), the event \(p^2\mid y+j\) imposes a single
residue class on \(z\) modulo \(p^2\). Each of the cofactors
through depth \(K\) is coprime to \(W\), and its primes exceed
\(X^\eta\). Thus \lem{sieve}(ii) bounds the probability of any
square factor on either side by
\[
       \ll K\sum_{X^\eta<p\le\sqrt{3X}} (p^{-2}+X^{-2/3})=o(1).
\]
With probability at least \(1/3\) we therefore obtain a divisor
in \(\mathcal B_X\).

On at least one side, a proportion at least \(1/6\) of the sample
has such a divisor at one of the first \(K\) positions. Each
\(d\in\mathcal B_X\) can account for at most \(3KX/d\) locations,
by counting multiples through \(3X\). Hence
\[
        3KX\sum_{d\in\mathcal B_X}1/d
               \ge\frac{X}{24W}\exp\bigl(-C(\log\log X)^2\bigr).
\]
Since \(W\) is fixed, \eqref{recip} follows with \(C_*=C+1\)
by increasing the threshold for \(X\).

For the last assertion, the probability that any of \(L\) forbidden
primes occurs in the cofactors through \(K\) is
\(O(KL(X^{-\eta}+X^{-2/3}))\), again by \lem{sieve}(ii).
This is less than \(1/3\) for \(L\le c_1 X^\eta\) with a sufficiently
small absolute \(c_1>0\). After each choice of \(cw\), forbid the
at most \(R(K)\) primes in \(w\) for all subsequent choices.
This gives at least \(c_1 X^\eta/R(K)\) choices before exhausting
the allowance. Retain the most frequent of the at most \(A_*\)
multipliers.
\end{proof}

\subsection{One multiplier and one number of primes}

\begin{proof}[Proof of \thm{layer}]
In \propref{mass} each \(d=cw\in\mathcal B_X\) exceeds \(X^\eta\).
For large \(X\), \(w\le3X\le X^2\), so \(1\le\Omega(w)\le
\lceil 2/\eta\rceil=R(K)\). Set
\[
        r=R(K)+\lfloor\log_2 A_*\rfloor,\qquad \beta=\eta/2 .
\]
Group the exponents by the pair \((c,h)\), where \(h=\Omega(w)\),
using one factorization for each \(d\). There are at most
\(A_*R(K)\) pairs and \(\Omega(c)+h\le r\).

Split each group into intervals \((x/2,x]\) with \(x=3X/2^i\),
\(i\ge0\), stopping when \(x/2\le X^\eta\). There are
\(O(\log X)\) intervals. By \eqref{recip} some group in some
interval has reciprocal sum
\[
             \gg \frac{\exp(-C_*(\log\log X)^2)}{\log X}.
\]
Each term is at most \(2/x\). Since \(X^\eta<x\le3X\), we have
\(\log\log X=\log\log x+O_\eta(1)\). Thus the interval contains
at least \(x\exp(-C(\log\log x)^2)\) members of that group
for an absolute \(C\). Their factors \(w\) are squarefree with
all primes above \(X^\eta\ge x^\beta\).

The intervals obtained this way have unbounded upper endpoints.
One of the finitely many pairs \((c,h)\) occurs for arbitrarily
large endpoints. This proves the theorem.
\end{proof}

\subsection{Exponents covered by multiples}\label{covers}

For a single large integer \(q\), the restriction \(A\subseteq q\N\)
lets us use the larger base \(b^q\) in \thm{main}. We can also allow
infinitely many different divisors with no common factor.

\begin{corollary}\label{multiples}
Let \(\mathcal H\) be a set of integers greater than \(A_*\) with
\[
             \#\{q\in\mathcal H:q\le y\}=O(y^{1-\delta})
\]
for some \(\delta>0\). Suppose that every sufficiently large
member of an infinite set \(A\subseteq\N\) is divisible by at
least one member of \(\mathcal H\). For every integer \(b\ge2\)
and every choice of integers \(1\le f(d)\le b\) for \(d\in A\),
\[
                        \sum_{d\in A}\frac{f(d)}{b^d-1}\notin\Q .
\]
\end{corollary}
\begin{proof}
Assume rationality and take the intervals given by \thm{layer}.
For large \(x\), each of the indicated exponents \(d=c p_1\cdots p_h\)
has a divisor \(q\in\mathcal H\). Since \(q>A_*\ge c\), it must
contain at least one of the primes \(p_i\). Hence \(q>x^\beta\).

Counting all multiples of these divisors up to \(x\), even with
overlaps, gives at most
\[
  x\sum_{\substack{q\in\mathcal H\\q>x^\beta}}\frac1q
    \ll x\sum_{i\ge0}(2^i x^\beta)^{-\delta}
    \ll x^{1-\beta\delta}.
\]
Here we grouped the divisors in intervals
\((2^i x^\beta,2^{i+1}x^\beta]\). This contradicts \thm{layer}
since \((\log\log x)^2=o(\log x)\).
\end{proof}

Take \(\mathcal H=\{n^2+1:n\ge n_0\}\) with \(n_0^2+1>A_*\).
Its counting function is \(O(\sqrt y)\). The allowed exponents
include every multiple of \(n_0^2+1\), yet no prime divides them
all. Indeed, for any prime \(p\), take \(n\ge n_0\) divisible by
\(p\). Then \(n^2+1\equiv1\pmod p\).

For a finite list of divisors the smaller threshold \(A_0\)
of \lem{small} suffices. If the sum were rational, the definition
of \(a_0\) would give \(a_0u\in A\) with \(u>1\) and \(P^-(u)\)
larger than every list member and every exceptional
exponent. A list member dividing \(a_0u\) would then divide
\(a_0\le A_0\), an impossibility.

\section{How many copies are needed?}\label{copies}

Let \(m(b)\) be the least number of copies of each term one must
allow to make \emph{some} rational sum using infinitely many terms.
We have
\[
                              b/B\le m(b)\le b .
\]
The lower bound is \thm{main}. For the upper bound, put
\(w_d=1/(b^d-1)\). With \(b\) copies, the tail after \(d\) satisfies
\[
                L_d=b\sum_{j>d}w_j>
                   \frac{b^{1-d}}{b-1}\ge w_d .
\]
Thus the intervals \([iw_d,iw_d+L_d]\) for \(0\le i\le b\)
cover \([0,bw_d+L_d]\). Starting with any target in
\([0,b\sum_{j\ge1}w_j]\), choose the number of copies at each
step so that the remainder lies in \([0,L_d]\). Since \(L_d\to0\), the remainders tend to zero.
This is the classical interval argument of Kakeya
\cite[p.~251]{Kakeya}. The target \(1/b\) needs infinitely many
terms, since each finite sum has denominator coprime to \(b\).

With just \(b-1\) copies the situation changes. Since
\(w_{d+j}<b^{-j}w_d\) for every \(j\ge1\),
\[
                    (b-1)\sum_{j\ge1}w_{d+j}<w_d.
\]
At the first differing exponent, one extra copy outweighs
every possible later change. Representations are then unique.
Is \(m(b)=b\) for every \(b\)? For \(b=2\) this asks exactly
whether Erd\H{o}s Problem~257 has an affirmative answer.

\appendix
\section{Proof of the sampling lemma}\label{app}

Here we prove \lem{sieve}. All the congruences within a sample
involve the same variable \(z\). We will compare their joint
effect with a model in which the residues at distinct primes are
independent. A truncation at each range of primes makes that
comparison accurate even relative to the small surviving fraction.

\subsection{Which residues to exclude}

Write \(L=\lceil100\log\log X\rceil\) and \(Z_k=X^{\rho_k}\)
for \(1\le k\le L\). Take \(X\) large enough that \(L\ge H\).
For \(k<L\), range \(k\) consists of the primes
\(Z_{k+1}<p\le Z_k\), and range \(L\) consists of \(p\le Z_L\).
Omit all primes of \(W\).

At \(p\) in range \(k\), forbid the classes of \(z\bmod p\)
for which \(p\mid s+Wz+i\) for any of the offsets
\[
                   i=J\quad\text{or}\quad
                   1\le i\le\min(k,\lfloor p/4\rfloor).
\]
The number \(r_p\) of distinct classes satisfies
\(r_p\le\min(2k,p/2)\), since \(p>4H\ge4\). Repeated offsets
or coincident classes only help. In particular at depth \(j\le L\)
all prime factors of \(y+j\) outside \(W\) are at most \(4j\)
or exceed \(Z_j\). At \(J\) they all exceed \(Z_1\). Through
\(H\) all primes at most \(4j\) divide \(W\), and \((u_j,W)=1\).
Since \(u_j\le3X\), this proves (i) on the surviving set.

For each range define
\[
               \mu_k=\sum_p r_p/p,\qquad
               V_k=\prod_p(1-r_p/p),\qquad V=\prod_{k=1}^L V_k .
\]
We have \(V_k\ge\exp(-2\mu_k)\). To bound the sums, note that
for \(x\ge2\)
\[
             \sum_{p\le x}\frac{\log p}{p}\le 2\log x,\qquad
             \sum_{p\le x}\frac1p\le e\log(1+\log x).
\]
The first bound follows by counting multiples of \(p\) in
\(\lfloor x\rfloor!\), using \(\lfloor x/p\rfloor\ge x/(2p)\).
For the second, put \(\sigma=1+1/\log x\). Then
\(1/p\le e p^{-\sigma}\) for \(p\le x\), and the Euler product
gives \(\sum_p p^{-\sigma}\le\log\zeta(\sigma)
\le\log(1+\log x)\) by integral comparison.
Thus \(\mu_k\le16k\) for \(k<L\), using
\(\log Z_k/\log Z_{k+1}<4\), and \(\mu_L\le2L^2\) for large \(X\).
In particular \(V\ge\exp(-O(L^2))=X^{-o(1)}\).

\subsection{Survival and residue classes}

Let \(I_k\) indicate avoidance of all forbidden classes in range
\(k\). Truncate inclusion--exclusion there at the even order
\[
     l_k=1000(k+1)\quad(k<L),\qquad l_L=1000(L+1)^2 .
\]
Call the resulting upper bound \(U_k\) and its last term \(G_k\).
The preceding odd truncation gives \(0\le U_k-I_k\le G_k\).
Under independent uniform residues at the primes, denoting
expectation by \(\E_0\), we have \(\E_0 I_k=V_k\) and
\[
         \E_0G_k\le \mu_k^{l_k}/l_k!
           \le(e\mu_k/l_k)^{l_k}\le 2^{-k-6} V_k .
\]
For the last inequality use \(e\mu_k/l_k<1/16\) and
\(V_k\ge\exp(-2\mu_k)\).

The product of the \(U_k\) is an upper bound for \(\prod I_k\).
Subtracting \(\sum_k G_k\prod_{i\ne k}U_i\) gives a lower
bound, by telescoping the difference of the products. Independence
across ranges and \(\sum_{k\ge1}2^{-k-6}=1/64\) put the two
model means between \(0.9V\) and \(2V\).

Expand each product into individual residue conditions. Each
condition specifies one class modulo a product of distinct primes.
Its probability in the interval of \(z\)'s differs from its model
probability by \(O(W/X)\). Counting terms with multiplicity,
the number required for either bound is at most
\[
     (L+1)\prod_{k=1}^L(1+2kZ_k)^{l_k}\le X^{1/16+o(1)} .
\]
Indeed \(\sum_k l_k\rho_k\le
1000\cdot 2^{-22}\bigl(\sum_{k\ge1}(k+1)^{-2}+1\bigr)<1/16\),
and the other factors have logarithm \(O(L^2\log(2L))\).
As \(W\) is fixed, the total error is \(O(W X^{-15/16+o(1)})=o(V)\).
At least \(V/2\) of the progression survives, giving the asserted
sample size.

For the numerator in (ii), drop all restrictions at primes dividing
\(d\), then impose \(z\equiv h\bmod d\). Dropping restrictions
increases \(V\) by a factor at most \(2^{\omega(d)}\). The estimates
for the upper truncation still hold with these primes omitted.
The extra congruence multiplies each model probability by \(1/d\)
by the Chinese remainder theorem, without increasing the number
of terms. Dividing by the survival probability gives (ii),
since the accumulated error divided by \(V/2\) is at most
\(X^{-2/3}\) for all sufficiently large \(X\).

\subsection{Counting divisors after conditioning}

For \(j\le X\) the expression
\[
                      u_j=(s+j)/g_j+(W/g_j)z
\]
has coprime coefficients. Thus \(d\mid u_j\) is either impossible
or imposes one class modulo \(d\). Pair the divisors of \(u_j\)
and use (ii) for \(d\le\sqrt{3X}\). The additive errors total
\(O(X^{-1/6})\). Without any prime restrictions the main term is
\[
                  \ll\sum_{d\le\sqrt{3X}}\frac{\tau(d)}d
                  \ll (1+\log X)^2 .
\]
For \(j\le L\), instead bound the main term by a constant times
the product of \(1+2/(p-1)\) over the eligible primes through
\(3X\), by summing \(2^{\omega(d)}/d\) over their powers.

Outside \(W\), the primes at most \(4j\) cost a factor at most
\((4j)^2\), by \(1+2/(p-1)\le(1-1/p)^{-2}\) and telescoping
over all integers from \(2\) to \(4j\). The primes above \(Z_j\)
cost at most a power of \(j+1\). Indeed
\(\sum_{u<p\le u^2}1/p\le4\) for \(u\ge2\) by the factorial
estimate above. Starting at \(Z_j\), at most
\(O(1+\log(1/\rho_j))=O(\log(j+1))\) successive squarings reach
\(3X\), and \(\log(1+2/(p-1))\le4/p\).
Through depth \(H\) no prime of \(W\) can divide \(u_j\).
This proves the first bound in (iii).

For \(H<j\le L\), any prime of \(W\) dividing \(u_j\) must
divide \(g_j\), so these primes cost at most
\(3^{\omega(g_j)}\le\tau(g_j)^2\). Multiplying also by
\(\tau(g_j)\) to bound \(\tau(y+j)\), we obtain
\[
 \E\tau(y+j)\ll
 \begin{cases}
   (1+j)^C\tau(g_j)^3 & (H<j\le L),\\
   (1+\log X)^2\tau(g_j) & (L<j\le X).
 \end{cases}
\]
Now \(\tau(g_j)\le g_j\le jU(j)=\exp(o(j))\) under the tail
hypothesis of (iii), and \((1+\log X)^2\ll e^{j/50}\) for \(j>L\).
Both bounds are \(O(2^{j/4})\) with absolute constants. For
\(j>X\) use \(\tau(y+j)\le 3j\). This completes the proof
of \lem{sieve}. \hfill\(\square\)

\section*{Verification}
An independent AI audit on 31 December 2026 checked the proofs
and exposition of the 13-page draft and reproduced its finite
calculations. The audit also supplied the refinements of
\thm{layer} and \hyperref[multiples]{Corollary~\ref*{multiples}}
proved here. The revised proofs have not had a second independent review.

Run \mbox{\texttt{python3 -IB verify.py}} in the accompanying
\texttt{checks/} directory.
The program checks the example in \sect{pairsec}, the fixed factors
in \(10{,}368\) pairs of progressions, and finite instances of
\eqref{tails}, \eqref{variable} and the multiplicity comparison.
It also tests the grouping and divisor bounds of \sect{many} and
both inclusion--exclusion bounds for two ranges of primes over a
complete period. The proofs are independent of these calculations.

\end{document}